\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[margin=29mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{134B62}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\Ht}{\mathcal H}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\DeclareMathOperator{\wt}{wt}
\title{\bfseries Multiscale rigidity and congruence transfer\\for integer parts of rational powers}
\hypersetup{
  pdftitle={Multiscale rigidity and congruence transfer for integer parts of rational powers},
  pdfauthor={YURI ODAGIRI},
  pdfsubject={Preprint}
}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 24 December 2026\\[2pt]\small \href{https://doi.org/10.5281/zenodo.25584540}{doi:10.5281/zenodo.25584540}\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}

\begin{document}
\maketitle
\vspace{-1.8em}
\begin{abstract}
Let $A=a/b>1$ be a nonintegral rational number in lowest terms,
$X=A^m$ and $P=\floor X$. Fix integer polynomials $F_i$ in $X$ and
the integer parts of finitely many positive integral powers of $X$,
including $P$. Fix $\epsilon>0$. For all sufficiently large $m$ and
all integers $u_i$ with $\prod_i\max(1,|u_i|)\le P^{1-\epsilon}$,
the sum $\sum_i u_iF_i$ vanishes modulo $P$ in $\Z[1/b]$ if and only
if it vanishes in $\Q$ upon setting $P=0$ while keeping the rounding
errors fixed. In particular, every integer congruence
$\floor{X^9}\equiv d\floor{X^3}+c\bmod P$ then satisfies
$\max(1,|c|)\max(1,|d|)>P^{1-\epsilon}$.
The underlying separation theorem allows arbitrary rationally
independent positive growth rates for inverse powers of $A$ and unrelated
distinct positive rates for floors. The inverse powers together with
the floors are algebraically independent over the field of rational
germs of sublinear logarithmic height along any nonprincipal
ultrafilter. The same holds when each floor is divided by its
underlying power. We also obtain nonvanishing and gcd estimates
for polynomials with such coefficients.
\par\smallskip
{\footnotesize\noindent\textit{2020 Mathematics Subject Classification.} 11J87, 11J85, 11A07.\par
\par}
\end{abstract}

\section{The congruence and the exact identity}

Throughout $A=a/b$ with coprime integers $a>b>1$. Write $R=\Z[1/b]$.
Fix distinct positive integers $w_0=1,w_1,\ldots,w_J$ and put
\[
 X=A^m,\quad Y_j=\floor{X^{w_j}},\quad P=Y_0,\quad
 E_j=Y_j-X^{w_j},\qquad \theta=X-P,\qquad \Delta_j=E_j+\theta^{w_j}.
\]
In particular $\Delta_0=0$. Use the same letters for formal variables
when writing polynomials. For an integer vector $u$ let
$\Ht(u)=\prod_i\max(1,|u_i|)$.

\begin{theorem}[Transfer]\label{th:transfer}
Fix integers $J,t\ge0$, $F_1,\ldots,F_t\in\Z[X,Y_0,\ldots,Y_J]$ and $\epsilon>0$.
For every sufficiently large positive integer $m$ and every
$u\in\Z^t$ with $\Ht(u)\le P^{1-\epsilon}$,
\begin{equation}\label{eq:transfer}
 \sum_i u_iF_i(X,Y)\in PR
 \quad\Longleftrightarrow\quad
 \sum_i u_iF_i(\theta,0,\Delta_1,\ldots,\Delta_J)=0\quad\text{in }\Q .
\end{equation}
The implication from right to left holds for every $m$ and every $u$.
\end{theorem}

The second point has a simple description in the coordinates
$(Y_0,E_0,\ldots,E_J)$. The inverse change of variables
$X=Y_0-E_0$, $Y_j=E_j+(Y_0-E_0)^{w_j}$ for $j\ge1$ is polynomial over
$\Z$. Thus the specialization in \eqref{eq:transfer} takes $(P,E)$ to
$(0,E)$, keeping all the errors fixed.

To see the reverse implication, note that $P$ divides $X^d-(X-P)^d$ in $R$ for every $d\ge0$.
The two points have the same image in $R/PR$, so their polynomial
evaluations agree there. For $N\in\Z$ one has
\[
 N\in PR\quad\Longleftrightarrow\quad P\mid b^kN
 \text{ in }\Z\text{ for some }k\ge0.
\]
This follows by clearing the denominator of the multiplier of $P$.
When $\gcd(P,b)=1$, this is equivalent to $P\mid N$.

\begin{example}
Take $X=13/2$, $w_1=3$. Then $P=6$, $Y_1=274$ and $\Delta_1=-1/2$.
The polynomial $2Y_1+1$ gives zero at the second point and $549$ at the
first. We have $6\mid 2\cdot549$ and $6\nmid549$. Thus even for a
polynomial in the floors alone the elementary implication requires care
about the ring.
\end{example}

\begin{corollary}[Three stages]\label{cor:three}
For every $\epsilon>0$, for all sufficiently large $m$, and for all $c,d\in\Z$,
\[
 \floor{X^9}\equiv d\floor{X^3}+c\pmod P
 \quad\Longrightarrow\quad
 \max(1,|c|)\max(1,|d|)>P^{1-\epsilon}.
\]
The congruence is an ordinary integer congruence. There is no primality
condition on any of the floors.
\end{corollary}

Taking $m=3^n$ gives three consecutive terms of the sequence
$\floor{A^{3^n}}$ associated with prime-representing constants
of Mills type \cite[\S1]{Sa}. The exponent in Corollary~\ref{cor:three}
is sharp. Let $C_m$ be the minimum of the product over all solutions.
Taking $d=0$ and a least absolute residue for $c$ gives $C_m\le P/2$
for $P\ge2$. Hence $\log C_m/\log P\to1$.

In Theorem~\ref{th:transfer} the multipliers may grow exponentially in
$m$. For example, one can reach $\floor{P^{1-\epsilon}}$ with all
others equal to $1$, for any fixed $0<\epsilon<1$. At $\epsilon=0$
the constant form $1$ with multiplier $P$ already violates the forward
implication.

\paragraph{Proof outline.}
Theorem~\ref{th:scales} separates two families of sequences.
The inverse powers $A^{-m_j}$ are distinguished by their exponential
rates. The normalized floors $\floor{A^{n_i}}/A^{n_i}$ all tend to
one, but subtracting one reveals a second set of rates. The Subspace
Theorem lets us use both sets simultaneously. Passing back to the
floors does not require a relation between the rates.
Corollary~\ref{cor:fixed} then rules out persistent polynomial relations
among $X$ and the floors and bounds the valuation of $P$ at each fixed
prime. Section~\ref{sec:reduction} reduces the multipliers to an
independent subtuple using rational functions of the errors alone.
For independent multipliers, Section~\ref{sec:ind} shows that the
congruence forces each polynomial to be divisible by $Y_0$. This gives
the required vanishing at $Y_0=0$. The gcd estimate in
Theorem~\ref{th:gcd} is a separate application of the same separation
of scales.

\paragraph{Related questions.}
Theorem numbers in citations refer to the indicated arXiv versions.
Corvaja and Zannier \cite[Theorem~1]{CZ} show that if powers of a real
algebraic number greater than one come exponentially close to integers
infinitely often, some positive power is a Pisot number. Their Main
Theorem allows an integer multiplier. Kumar and Prasad
\cite[Theorem~1.3]{KP} study sums of powers of a nondegenerate tuple
of algebraic numbers with a common integer multiplier and moving
coefficients of sublinear logarithmic height. In \eqref{eq:transfer}
the polynomials involve the floors themselves. One floor supplies
the modulus and the integer multipliers vary subject to a product bound.

\section{The height estimate and independent scales}\label{sec:scale}

For $q\in\Q$ let $h(q)=\log\max(|u|,v)$ when $q=u/v$ is in lowest
terms with $v>0$. Normalize $|p|_p=p^{-1}$ and use the ordinary absolute
value at infinity. Let $S$ be a fixed finite set of places containing
infinity and every prime dividing $ab$. An $S$-integer is a rational
number integral at every place outside $S$.

We frequently refine an infinite sequence of indices. Given finitely
many rational sequences, enumerate all rational polynomials in them.
At each step keep an infinite set on which the polynomial is either
always zero or never zero. Along an increasing diagonal subsequence each
test eventually has a constant outcome. Modulo eventual equality the
resulting ring is a domain, and its fraction field can be evaluated
after discarding finitely many indices for any fixed finite list of
functions. Every nonzero function stays nonzero on every further
subsequence, up to finitely many exceptions. We call such a choice
\emph{generic}. This is the function field of the corresponding
irreducible tail closure. In the subsequence formulation, algebraic
independence is taken in this field.

\begin{lemma}[Change of basis]\label{lem:st}
Let $n\ge1$. Suppose that each nonzero rational linear combination of
the coordinates of $z_N\in\Q^n$ is eventually nonzero, and $h(z_{N,i})=O(N)$.
Suppose $D_N z_N/g_N$ is $S$-integral, where $D_N,g_N$ are positive
integers, $\log D_N=o(N)$, and $g_N$ is supported outside $S$.
For each $v\in S$ choose a fixed basis $\mathcal B_v$ of rational linear
forms in $n$ variables. Then
\begin{equation}\label{eq:st}
 n\log g_N\ \le\
 \sum_{v\in S}\sum_{L\in\mathcal B_v}\log|L(z_N)|_v + o(N).
\end{equation}
This also holds for a choice among finitely many lists of bases.
\end{lemma}

\begin{proof}
The projective height $H(z)=\prod_v\max_i|z_i|_v$ is unchanged by
scalar multiplication and its logarithm is at most $\sum_i h(z_i)$.
Replacing $z_N$ by $D_N z_N/g_N$ adds
$n\sum_{v\in S}\log|D_N/g_N|_v\le n\log D_N-n\log g_N$ to the sum.
A failure with a fixed positive linear margin
would therefore give a product at most $\exp(-\eta N)$, hence at most
$H(z_N)^{-\delta}$ for some $\delta>0$. In dimension at least two the
$S$-integer form of Schlickewei's theorem \cite[Theorem~2.3$^\prime$]{B}
puts these vectors in finitely many proper rational subspaces. One
subspace would recur infinitely often. For $n=1$ apply the product
formula to the nonzero $S$-integer, allowing a constant factor for the
chosen forms. A finite choice of lists can be frozen on a subsequence.
\end{proof}

For $s\ge1$, let $n_i=n_i(N)$ and $m_j=m_j(N)$ be positive integers with
\[
 n_i/N\to\lambda_i\quad(1\le i\le s),\qquad
 m_j/N\to\rho_j\quad(1\le j\le r).
\]
Suppose $0<\lambda_1<\cdots<\lambda_s$ and the positive $\rho_j$ are
linearly independent over $\Q$. Write
\[
 U_j=A^{-m_j},\qquad B_i=A^{n_i},\qquad
 T_i=\floor{B_i},\qquad V_i=T_i/B_i.
\]
For any finite tuple $c$ of rational sequences of height $o(N)$ take a
generic subsequence for $(c,U,V,T)$ and put $K=\Q(c)$.

\begin{theorem}[Separation of scales]\label{th:scales}
Each of the two tuples
\[
 (U_1,\ldots,U_r,V_1,\ldots,V_s),\qquad
 (U_1,\ldots,U_r,T_1,\ldots,T_s)
\]
is algebraically independent over $K$. There is no condition relating
the two lists of rates.
Both statements hold for germs along any nonprincipal ultrafilter on
the positive integers, with all limits taken along that ultrafilter and
$K$ replaced by the field of all rational germs of height $o(N)$.
\end{theorem}

These are two separate independence assertions. For $m_1=n_1=N$,
we have $V_1=U_1T_1$.

\begin{proof}
Assume a nonzero polynomial relation in $U,V$. Take a rational basis
$g_l$ of the span of its coefficients in $K$. Choose a box
$0\le\nu_j\le a_j$, $0\le\alpha_i\le b_i$ containing its support
and consider the two lists
\[
       g_l U^\nu V^\alpha,\qquad g_l U^\nu (V-1)^\alpha .
\]
Binomial expansion in both directions shows that the two lists
span the same rational space of functions.

\smallskip
\noindent\emph{The vector and the local forms.}
Choose a basis $f_1,\ldots,f_n$ from the first list and set
\[
 z_N=(f_1(N),\ldots,f_n(N)),\qquad
 D_N=\prod_l\operatorname{den}(g_l(N)).
\]
Here $\operatorname{den}$ is the positive reduced denominator.
Each $g_l$ is a fixed rational function of $c$, so $h(g_l(N))=o(N)$
and $\log D_N=o(N)$. The powers of $A$ are $S$-units and the $T_i$
are integers. Hence $D_Nz_N$ is $S$-integral, and the coordinates of
$z_N$ have height $O(N)$. Genericity makes every nonzero rational
linear combination of them eventually nonzero.

At each $v\in S$ we may choose any basis $f_{v,1},\ldots,f_{v,n}$
from either list. Write $f_{v,j}=\sum_i c_{v,ji} f_i$ in the space
of functions. The forms in Lemma~\ref{lem:st} are
$L_{v,j}(Z)=\sum_i c_{v,ji} Z_i$. Their matrices are fixed and
invertible over $\Q$. We take $g_N=1$ in that lemma.

\smallskip
\noindent\emph{The weights.}
Give each column the weight $D=\nu\cdot\rho+\alpha\cdot\lambda$.
At a finite place $p$, integrality of the $T_i$ gives
\[
 \begin{aligned}
 \log|g_l U^\nu V^\alpha|_p
 &\le \Bigl(\sum_j\nu_jm_j+\sum_i\alpha_i n_i\Bigr)\log|b/a|_p+o(N)\\
 &=ND\log|b/a|_p+o(N).
 \end{aligned}
\]
At infinity use the second list. Since $|V_i-1|\le B_i^{-1}$,
we have $\log|g_l U^\nu(V-1)^\alpha|\le -ND\log A+o(N)$.

Write $L,M$ for the minimum and maximum sums of $D$ over extracted
bases of the first list, and $L',M'$ for the second. The subspaces
spanned by columns with $D\le d$ coincide for every $d$, by expansion
in both directions. Greedily scanning columns in increasing order attains
the rank of every such subspace at the corresponding cutoff. This
minimizes the sum, so $L=L'$. Use a minimizing basis at $p\mid a$, a
maximizing one at $p\mid b$, and a maximizing shifted basis at infinity.
Indeed, the sums of $\log|b/a|_p$ over $p\mid a$ and $p\mid b$
are $\log a$ and $-\log b$, respectively. At any other finite place
in $S$ the weight contributes zero. Dividing \eqref{eq:st} by $N$
and passing to the limit gives
\[
 0\le L\log a-M\log b-M'\log A
   =-(M-L)\log b-(M'-L')\log A\le0 .
\]
Since $b>1$ and $A>1$, both differences must vanish. Thus
all extracted bases of each list have the same weight sum.

\smallskip
\noindent\emph{Splitting relations by weight.}
Express a column in an extracted basis. Each basis column used with nonzero
coefficient can be exchanged for it, so they have the same weight.
Every relation therefore splits into relations of single weights in
either list.

Let $W_{\Q}$ be the formal vector space on the first list, treating
the $g_l$ as basis labels. The second list is another basis by binomial
expansion. Let $R_0$ be the kernel of evaluation in the sequence field.
Extend both spaces to $\R$. By the splitting just proved, the two
diagonal weight operators preserve $R_{0,\R}$. In the original
coordinates they are
\[
 D_0=\sum_j\rho_j U_j\partial_{U_j}
       +\sum_i\lambda_i V_i\partial_{V_i},\qquad
 D_1=D_0-\sum_i\lambda_i\partial_{V_i}.
\]
Repeated commutation of $D_0-D_1$ with $D_0$ gives, up to sign,
$\sum_i\lambda_i^k\partial_{V_i}$ for $k=1,\dots,s$.
The coefficient matrix is invertible since the $\lambda_i$ are distinct
and positive. Thus each $\partial_{V_i}$ preserves $R_{0,\R}$ and,
having rational matrix, also $R_{0,\R}\cap W_{\Q}=R_0$.
Differentiating according to
a monomial of maximal total $V$-degree leaves a nonzero polynomial in
$U$ over $K$ as a relation. For distinct $\nu$, the slopes
$-(\nu\cdot\rho)\log A$ are distinct, while each nonzero coefficient
has logarithmic absolute value $o(N)$. The term of greatest slope cannot
cancel. This proves the first assertion.

First suppose $\lambda_i=\sum_jw_{ij}\rho_j$ with $w_{ij}\in\Z$.
Then
\[
 C_i=A^{n_i-\sum_j w_{ij}m_j},\qquad
 T_i=C_iU^{-w_i}V_i .
\]
The exponent in $C_i$ is $o(N)$, so $h(C_i)=o(N)$. Adjoin the $C_i$
to $c$ and apply the first assertion. This is still a generic sequence,
since $C_i=T_iU^{w_i}/V_i$. The displayed Laurent substitution is
invertible over the enlarged coefficient field with the $U_j$ adjoined.

For general rates, take a basis from the union of the two lists for
their rational span. Divide its elements by a common denominator of
the coordinates to obtain positive numbers $\beta_l$ such that all
$\lambda_i$ and $\rho_j$ are integer combinations of the $\beta_l$.
Set $W_l=A^{-\floor{N\beta_l}}$. As above, each $U_j$ is a Laurent
monomial in $W$ times a coefficient of height $o(N)$. Pass to a further
generic subsequence including $W$ and these coefficients and call the
enlarged coefficient field $K'$. The preceding case makes $T$
algebraically independent over $K'(W)$, hence over its subfield
$K(U)$. Since $U$ is already independent over $K$, the result follows.
The passage to a further subsequence is harmless because each nonzero
element of the original sequence field remains nonzero.

For the last assertion, identify two rational sequences if they agree
on a set in the ultrafilter. The usual height inequalities make the
classes of height $o(N)$ a field. A putative nonzero relation uses only
finitely many coefficients. Choose a subsequence on which it holds,
one selected coefficient stays nonzero, and the required limits hold
in the ordinary sense. At stage $k$, intersect the sets for these two
tests with the sets where all ratios defining the limits are within
$1/k$ of their limits. This finite intersection belongs to the
ultrafilter and is infinite. A further generic subsequence contradicts
the corresponding assertion just proved.
\end{proof}

For the local size and gcd estimates below we choose the $\rho_j$
by applying the same basis construction to the $\lambda_i$ alone.
Put $m_j=\floor{N\rho_j}$ for large $N$ and include the $C_i$ among
the coefficients in $c$.

For $n_1=N,n_2=2N$ the powers themselves
satisfy $B_2=B_1^2$. For adjacent exponents $N,N+1$, the integer
$bT_2-aT_1$ is bounded, giving a relation with bounded moving constant
term. The distinct-limit hypothesis excludes this second example.

\section{Nonvanishing, local sizes and common divisors}

\begin{corollary}\label{cor:fixed}
For the scales of Section~\ref{sec:scale}, any sequence of nonzero
rational polynomials in $T$ of bounded degree with coefficient heights
$o(N)$ is eventually nonzero on evaluation. For integer polynomials of
this kind and each fixed prime $p$, the valuation of the value is $o(N)$.

Fix distinct positive integers $d_i$ and put $T_i=\floor{X^{d_i}}$.
Let $f_m$ be nonzero rational polynomials in $(X,T)$ of uniformly
bounded total degree with coefficient heights $o(m)$. Then
$f_m(X,T)\ne0$ for all sufficiently large $m$. Writing $e_m$ for the
$X$-degree after $T_i=Z_i+X^{d_i}$ with the $Z_i$ held fixed, we have
\[
 \log|f_m(X,T)|=e_m\log X+o(m).
\]
\end{corollary}

\begin{proof}
On a hypothetical infinite exceptional set take a generic subsequence
including all the coefficients in $c$. Some fixed coefficient is nonzero
throughout after refinement, since the support is bounded. Apply
Theorem~\ref{th:scales}. In the fixed case use $N=m,\rho_1=1$ and
$w_{i1}=d_i$, so $U_1=X^{-1}$. Clearing a power of $U_1$ retains a
nonzero polynomial.

To obtain the size assertions, work along a generic subsequence of any
proposed exceptions. In the two lists of the preceding proof take
independent coefficient functions $g_l$ spanning all coefficients needed.
One may enlarge the box and allow a fixed negative lower endpoint for
each $\nu_j$, since the $U_j$ are units. Both lists are now bases by
Theorem~\ref{th:scales}, and the sum of all upper weights over $S$ is
zero. At a chosen place replace one term of largest upper weight in
the support of the polynomial by that polynomial. This is an invertible
rational basis change after expansion in the $g_l$. A loss of $\eta N$
from that upper weight would violate Lemma~\ref{lem:st}.

At a finite place include $p$ in $S$ and expand each $T_i$ as
$C_i U^{-w_i}V_i$. Every term has $D=0$ since $w_i\cdot\rho=\lambda_i$.
At infinity in the fixed case use
$Z_i=T_i-X^{d_i}=U_1^{-d_i}(V_i-1)$, so $X^k Z^\alpha$ has $D=-k$.
The upper bounds follow from the triangle inequality and the lower
bounds follow from the replacement argument. Here and below a moving
support or degree can be fixed on a subsequence.
\end{proof}

For example, write $\|x\|$ for the distance to the nearest integer.
For fixed distinct positive integers $d_1,d_2$, the growth estimate
in Corollary~\ref{cor:fixed} applied to $Z_1-Z_2+j_m$ with a suitable
$j_m\in\{-1,0,1\}$ gives
$\log\|X^{d_2}-X^{d_1}\|=o(m)$. For $A=3/2$, Stephan
\cite[Theorem~4.5]{St} allows arbitrary gaps between the exponents.
For each rational $0<\vartheta<1$ only finitely many pairs $2\le k<l$
satisfy $\|(3/2)^l-(3/2)^k\|\le\vartheta^l$.

\begin{theorem}[Common divisors]\label{th:gcd}
For the general scales of Section~\ref{sec:scale}, let $F_N,G_N$ be
nonzero integer polynomials in $T$ of uniformly bounded degree and
coefficient heights $o(N)$. Suppose they are relatively prime over
$\Q$ at every index. Then
\[
 \log\gcd\bigl(F_N(T),G_N(T)\bigr)=o(N).
\]
\end{theorem}

\begin{proof}
Suppose $\log\gcd(F_N(T),G_N(T))\ge\eta N$ infinitely often for some
$\eta>0$. Pass to a generic subsequence of these indices with all
coefficients included in $c$. The polynomials $F,G$ over $K$ are
coprime. A factorization exhibiting a common nonconstant factor would
specialize to such a factorization for all sufficiently large indices
by keeping the relevant denominators and one positive-degree coefficient
nonzero. A nonzero constant polynomial already gives the bound.

Substitute $T_i=C_iU^{-w_i}V_i$ and multiply each Laurent polynomial
by a monomial in $U$ so its smallest exponent in each $U_j$ is zero.
Call the results $f,g\in K[U,V]$. They remain coprime. Indeed adjoining
indeterminates and inverting the $U_j$ preserves coprimality by unique
factorization, the substitution is an automorphism over $K[U^{\pm1}]$,
and neither result is divisible by a $U_j$. The monomials used in
clearing are units outside $S$. The new coefficients are polynomial
functions of $c$ of bounded degree. Enlarge the list $c$ by them so
that they have degree at most one in the new list.

Put $n=r+s\ge2$ and $N_D=\binom{D+n}{n}$. Let $B_L$ be the rational
span of all monomials of total degree at most $L$ in $c$, of dimension
$b_L$. With $D$ large and fixed choose $L$ with
$b_{L-1}\ge(1-D^{-2})b_L$. Otherwise the sequence $b_L$ would grow
exponentially, although the monomial count bounds it polynomially.
Let $d,e$ be the total degrees of $f,g$. In the space of polynomials
in $(U,V)$ of degree at most $D$ with coefficients in $B_L$, take
\[
 W=f B_{L-1}[U,V]_{\le D-d}+g B_{L-1}[U,V]_{\le D-e},
\]
where the notation prescribes a coefficient space. Over $K$ the kernel
of $(u,v)\mapsto uf+vg$ consists of $(hg,-hf)$ with
$\deg h\le D-d-e$. Project this kernel injectively onto $N_{D-d-e}$
of its monomial coordinates by taking independent coordinate rows.
After restricting coefficients to $B_{L-1}$ its rational dimension is
at most $b_{L-1}N_{D-d-e}$. Thus
\[
 \dim_{\Q} W\ge b_{L-1}(N_{D-d}+N_{D-e}-N_{D-d-e})
          =b_LN_D-O(b_LD^{n-2}),
\]
by the second finite difference of the polynomial $N_D$.

Multiply $f$ and $g$ by the indicated monomials and by elements of
a fixed rational basis of $B_{L-1}$. Extract a rational basis of $W$
from these generators and let $z_N$ be its evaluation vector.
Evaluation in the sequence field is injective by
Theorem~\ref{th:scales}. Each coordinate has height $O_{D,L}(N)$,
since $U,V$ have heights $O(N)$ and the coefficients have heights
$o(N)$. Let $D_N$ be the product of the denominators of the evaluated
basis of $B_{L-1}$, so $\log D_N=o(N)$. Let $g_N$ be the part of
$\gcd(F_N(T),G_N(T))$ supported outside $S$. There the $U_j$ are units
and the $V_i$ are integral. Hence $D_N z_N/g_N$ is $S$-integral.

Use the weights of Section~\ref{sec:scale} with a rational basis of
$B_L$ in place of the $g_l$. The shift at infinity preserves the total
degree cutoff. At each place order this full basis by increasing upper
weight, fixing ties once and for all. Intersect the successive initial
spans with $W$, extending a rational basis at each dimension increase.
This gives fixed changes of basis for Lemma~\ref{lem:st}.
Each added vector costs at most the current upper weight plus $o(N)$.
The full sum of weights is zero. Each omitted term costs $O(DN)$ and
there are $O(b_LD^{n-2})$ omissions per place. Consequently
\[
 (\dim W)\log g_N\le O(b_LD^{n-1}N)+o_{D,L}(N).
\]
The implied constant in the first term is independent of $D,L$.
The primes in $S$ contribute $o(N)$ by Corollary~\ref{cor:fixed}.
Divide by $N\dim W$ and let $N$ tend to infinity on the subsequence.
This gives $\eta\le O(1/D)$ for arbitrarily large $D$, a contradiction.
\end{proof}

\paragraph{Comparison with gcd estimates for units.}
Grieve and Wang \cite[Theorems~1.2, 3.1 and 3.2]{GW} treat moving
coprime polynomials of fixed positive degrees and slow height growth
at $S$-units. They obtain a bound on an infinite subsequence or an
exception involving translates of proper algebraic subgroups by points
of small height. Their estimate outside $S$ already allows both constant
terms to vanish. The estimate at places in $S$
uses a nonzero constant term. The dimension count and ordering of
monomials above parallel \cite[\S3.3]{GW}. Here we use rational
coefficient spaces $B_L$ and different bases in $V$ and $V-1$.
Corollary~\ref{cor:fixed} controls the places in $S$ directly.

Xiao \cite[Definition~1.2 and Theorem~1.3]{Xi} treats fixed coprime
polynomials that do not both vanish at the origin, evaluated at almost
$S$-units. In that notation our tuple of floors satisfies
\[
 h_{\bar S}(T)\ge h_{\bar S}(T_s)
 =\log T_s-\sum_{p\in S,\ p<\infty}v_p(T_s)\log p
 =\log T_s+o(N)
\]
by Corollary~\ref{cor:fixed}. Since $h(T)=\log T_s$ eventually and
$\log T_s\sim\lambda_s N\log A$, the condition
$h_{\bar S}(T)\le\delta h(T)$ fails eventually for every fixed $0<\delta<1$.

\section{Reducing the moving coefficients}\label{sec:reduction}

Return to the fixed $w_j$ of Section~1 and use $m$ for the height
parameter. Write $L=\log X$ and
\[
 R_S(z)=\prod_{p\notin S}p^{v_p(z)}\quad(0\ne z\in\Z).
\]
Corollary~\ref{cor:fixed} gives $\log R_S(P)=L+o(L)$, since
$P=X+O(1)$ and $v_p(P)=o(m)$ for each fixed $p$.

Give $X$ weight one and $Y_j$ weight $w_j$. Let $\Lcal_M$ be the
rational polynomial space of weighted degree at most $M$, of dimension
$N_M$. It has monomial bases in both $(X,Y)$ and $(X,E)$, since the
change of coordinates preserves the filtration. At finite $v$ give
$X^kY^\alpha$ the logarithmic upper bound $k\log|X|_v$, and at infinity
give $X^kE^\alpha$ the bound $kL$. The full sum over $S$ is zero.
For a nonzero fixed polynomial $G$ write $h_v(G)$ for the maximum of
these bounds in its expansion at $v$. Fixed rational coefficients and
finite sums cost at most $O_M(1)$ in these estimates.

We will use $N_M\asymp M^{J+2}$ and
$N_M-N_{M-D}=O_D(M^{J+1})$ for fixed $D$. The first estimate follows
by enclosing and inscribing boxes. For the second, after fixing the
$Y$-exponents only $D$ possible $X$-exponents can occur in the
difference. A superscript $0$ will mean that $Y_0$ is absent, so
$N_M^0=O(M^{J+1})$.

Call integer sequences $v_1,\ldots,v_s$ \emph{independent on} an
infinite set $T$ if for every fixed nonzero tuple of integer polynomials
$G_i(X,Y)$ the sum $\sum_i v_i G_i(X,Y)$ has only finitely many zeros
on $T$. This definition is unchanged with rational polynomial coefficients.

\begin{lemma}[Coefficient reduction]\label{lem:red}
Fix $\epsilon>0$ and an integer $t\ge1$. Suppose $u(m)\in\Z^t$ satisfies
$\Ht(u(m))\le P^{1-\epsilon}$ on an infinite set of positive integers $m$.
On an infinite subset $T$ there is an independent subtuple $v$ of $u$
and there are fixed integer polynomials $H,M_{ji}$ in the errors such that
\begin{equation}\label{eq:matrix}
 H(E)\ne0,\qquad H(E)u_j=\sum_i M_{ji}(E)v_i\qquad(m\in T).
\end{equation}
The empty subtuple is allowed.
\end{lemma}

\begin{proof}
Fix the set of zero entries on an infinite subset and discard them.
They can later be restored by zero rows. Take a generic subsequence
for $(X,Y,u)$. By Corollary~\ref{cor:fixed} its field contains
$K_0=\Q(X,Y)$, a rational function field. Take a maximal
$K_0$-linearly independent subtuple indexed by $B$. This gives the
required independence on the sequence. If all entries were zero, take $H=1$ and $s=0$.

For each $j\notin B$ among the retained indices let $I=B\cup\{j\}$.
There is a unique relation up to scale, say $\sum_{i\in I}u_iG_i=0$,
with polynomial coefficients having no common nonconstant divisor and
$G_j\ne0$. We show that each $G_i$ belongs to $\Q[E]$.

Use symbols $e_i$ and consider
$\bigoplus_{i\in I}e_i\Lcal_M$. Put $D=\max_{G_i\ne0}\deg_{\wt}G_i$.
The space of relations in this direct sum is precisely
$(\sum_i e_iG_i)\Lcal_{M-D}$. Indeed a rational-function multiplier
giving polynomial entries has constant denominator in lowest terms
by primitivity, and weighted degrees add under multiplication.
Give $e_i$ the extra weight $\log|u_i|_v$. Take largest weight first,
breaking ties by a fixed lexicographic order on indices and exponents.
This order is compatible with multiplication by a monomial, including
at primes with $\log|X|_v<0$. The leading terms of the relation times
the $N_{M-D}$ monomials are distinct. Deleting these columns leaves a
basis of the quotient by triangular elimination.

At each place the sum of removed weights is the sum for the multipliers
plus $N_{M-D}$ times the leading weight of the relation. The multiplier
sums cancel over $S$. The remaining upper weight is therefore
\begin{equation}\label{eq:weights}
 N_M\sum_{i\in I}\log R_S(u_i)
 -N_{M-D}\sum_{v\in S}\max_{i:G_i\ne0}
       \bigl(h_v(G_i)+\log|u_i|_v\bigr).
\end{equation}
If any $G_i$ written in $X,E$ has positive $X$-degree, the
infinite-place maximum is at least $L$. At $p\mid a$ at least one $G_i$
has a term free of $X$ by primitivity. At the other finite places at
least one term has nonnegative weight. Thus the maximum at each finite
place is at least $\sum_i\log|u_i|_p$ since each summand is nonpositive.
Writing $s_i=\log(|u_i|/R_S(u_i))\ge0$ gives the upper bound
\[
 N_M\sum_i\log|u_i|-N_{M-D}L-(N_M-N_{M-D})\sum_i s_i .
\]
On an infinite admissible set $\epsilon\le1$, and the first sum of
logarithms is at most $(1-\epsilon)L$. Fix $M$ so large that
$N_{M-D}/N_M>1-\epsilon/2$. The resulting negative multiple of $L$
contradicts Lemma~\ref{lem:st} applied to a fixed quotient basis.
Indeed the coordinates are $S$-integral up to fixed denominators,
have height $O_M(m)$ and have no recurring rational linear relation.
There are only finitely many choices of leading columns for fixed $M$,
so all changes of basis may be fixed on a further subsequence.

This proves the assertion about $G_i$. Multiplying the denominators
from the finitely many relations and clearing rational constants gives
\eqref{eq:matrix}. Nonzero polynomials in $E$ evaluate to nonzero values
eventually by Corollary~\ref{cor:fixed}. Delete the finite exceptions.
\end{proof}

\section{Congruences with independent coefficients}\label{sec:ind}

\begin{lemma}\label{lem:ind}
Fix $\epsilon>0$. Suppose $v_1,\ldots,v_s$ are independent on an
infinite set $T$ of positive integers and
$\Ht(v)\le P^{1-\epsilon}$ there. If fixed $G_i\in\Z[X,Y]$ satisfy
$\sum_i v_iG_i(X,Y)\in PR$ throughout $T$, then every $G_i$ is
divisible by the variable $Y_0$.
\end{lemma}

\begin{proof}
Put $f_i=G_i|_{Y_0=0}$. The same congruence holds since $Y_0=P$.
Suppose some $f_i$ is nonzero. Then $s\ge1$ and all $v_i$ can be
taken nonzero by independence. Let $D$ be the maximum weighted degree
of the nonzero $f_i$. With the same formal symbols as before consider
\[
 W_M=\bigoplus_{i=1}^s Y_0 e_i\Lcal_{M-1}
       \ \oplus\ \Big(\sum_i e_if_i\Big)\Lcal^0_{M-D}
       \quad\subseteq\quad \bigoplus_{i=1}^s e_i\Lcal_M.
\]
The second summand is free of $Y_0$, and its displayed multiplier map
is injective. Thus $n_M=\dim W_M=sN_{M-1}+N^0_{M-D}=sN_M+O(N_M/M)$.
Let $z_m$ be the vector obtained by evaluating the indicated monomial
multiples with $e_i=v_i$. Each coordinate has height $O_M(m)$ since
$1\le|v_i|\le P\le X$, $h(X)=m\log a$ and $0<Y_j\le X^{w_j}$.
Every nontrivial fixed rational linear combination is eventually
nonzero by independence. The congruence makes $z_m/R_S(P)$
$S$-integral. Thus we apply Lemma~\ref{lem:st} to $z_m$ with $D_m=1$
and $g_m=R_S(P)$.

At each place use the order of Section~\ref{sec:reduction}, with the
additional weights $\log|v_i|_v$. Select a basis of $W_M$ with distinct
leading columns. We count the missing $X$-exponents relative to the
full direct sum. At finite places the first summand accounts for all
columns containing $Y_0$. In each remaining copy the sum of $X$-exponents
is exactly
\[
 \sum_{k+\sum_{j\ge1} w_j\alpha_j\le M} k=N_{M-1}.
\]
Indeed $k-1$ splits in $k$ ways between the exponents of $X$ and $Y_0$,
both of weight one. The second summand uses distinct multiples of the
leading column of $\sum_i e_i f_i$. Their sum of $X$-exponents is
$N_{M-D-1}+O_D(N_M/M)$, the error coming from the fixed shift in
each of $N^0_{M-D}$ exponents. The missing sum at each finite place is
therefore $(s-1)N_M+O_D(N_M/M)$.

At infinity use $Y_0=X+E_0$. Multiplying by $X+E_0$ all monomials
of weight at most $M-1$ in $X,E$ produces leading columns covering
every positive $X$-exponent in each copy. Extend this echelon family
by eliminating the second summand against it. All missing exponents
are zero. For fixed $M$ only finitely many column orders are possible.
Elimination for each order is performed over $\Q$ on the fixed formal
space, yielding fixed independent linear forms on the evaluation vector.

At every place there are $O(N_M/M)$ missing columns. Their contributions
from the multipliers total $O((N_M/M)L)$ in absolute value since
$1\le |v_i|\le P$. Using $\sum_{p\in S,\ p<\infty}\log|X|_p=-L$,
the full weight minus the omitted weight and the common divisor term
in \eqref{eq:st}, divided by $N_M$, is at most
\[
 \sum_i\log R_S(v_i)+(s-1)L-s\log R_S(P)+O(L/M)+O_M(1).
\]
The first sum is at most $(1-\epsilon)L$. As $\log R_S(P)=L+o(L)$,
we may first fix $M$ large and then let $m$ grow, obtaining a negative
linear margin in \eqref{eq:st}. This contradiction proves $f_i=0$
for every $i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:transfer}]
The empty sum gives the assertion for $t=0$. Suppose $t\ge1$.
If the forward implication fails for arbitrarily large $m$, choose a
witness $u$ for each such index. Apply Lemma~\ref{lem:red} and multiply
the congruence by $H(E)\in R$. With
$G_i=\sum_j M_{ji}(Y-X^w)F_j(X,Y)$ we get
$\sum_i v_iG_i\in PR$. The subtuple has cost at most $\Ht(u)$.
Lemma~\ref{lem:ind} gives $Y_0\mid G_i$ as a polynomial identity.
Evaluate at $(\theta,0,\Delta_1,\ldots,\Delta_J)$. Each error variable
is unchanged, including $-\theta=E_0$. Multiplying by $v_i$ and summing
now yields
\[
  H(E)\sum_j u_j F_j(\theta,0,\Delta_1,\ldots,\Delta_J)=0 .
\]
Cancel the nonzero $H(E)$ in $\Q$. This contradicts the choice of
the witnesses and proves the asserted uniformity.
\end{proof}

\section{An elementary denominator obstruction}\label{sec:three}

\begin{proposition}\label{prop:den}
Let $x=a'/b'$ be a fraction in lowest terms, with $b'\ne0$. For arbitrary
integers $p,q,r,c,d$, the equality
\[
 r-x^9+(x-p)^9=d\bigl(q-x^3+(x-p)^3\bigr)+c
\]
implies $(b')^8\mid 9^8p$.
\end{proposition}

\begin{proof}
The binomial theorem after multiplication by $(b')^8$ gives
\[
 (b')^8(r-dq-c)=p\bigl(9(a')^8+b'k\bigr)
\]
for an integer $k$. Indeed all terms after the linear term in $p$
from the ninth power acquire a factor $b'$, as do all terms from the
cube difference. Put $z=9(a')^8$. Since $z+b'k$ divides
$z^8-(-b'k)^8$, we get $(b')^8\mid pz^8$. Cancel the power of $a'$ by
coprimality.
\end{proof}

\begin{corollary}\label{cor:error}
For $w_1=3,w_2=9$ and every base $A$ as above, all sufficiently large $m$ satisfy
$\Delta_2\ne d\Delta_1+c$ for every pair $c,d\in\Z$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:den} with $a'=a^m$, $b'=b^m$ would give
$b^{8m}\mid 9^8P$. Fix any prime $p\mid b$. By
Corollary~\ref{cor:fixed}, $v_p(9^8P)=o(m)$, which contradicts the
required lower bound $8m v_p(b)$ for large $m$. For $A<b^8$ one has
the elementary contradiction $0<9^8P\le 9^8 A^m<b^{8m}$ eventually.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:three}]
Apply Theorem~\ref{th:transfer} to $Y_2,Y_1,1$ with multipliers
$(1,-d,-c)$. A congruence of cost at most $P^{1-\epsilon}$ would
give $\Delta_2=d\Delta_1+c$, excluded by Corollary~\ref{cor:error}
uniformly in $c,d$.
\end{proof}

\section{Formal verification}\label{sec:lean}

The \href{https://github.com/ixixi/rational-power-floor-rigidity/tree/paper-20261224}{Lean 4 library for this version}
proves the results below for the stated range of bases and weights.
The proof uses the formalized Subspace Theorem
of \href{https://github.com/rwst/Subspace-Theorems/tree/e345643c2531c6902c38d316c3490f5b55b182cc}{Ralf Stephan}.
The repository pins Lean \code{4.35.0-rc3}, mathlib \code{5e0c4e5239cb}
and \code{Subspace-Theorems} \code{e345643c2531}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Declaration in \code{FloorRigidity}\\
\midrule
Theorem~\ref{th:transfer} & \code{transfer}\\
Converse, all $m,u$ & \code{power_equality_to_congruence}\\
Corollary~\ref{cor:three} & \code{Base.three_stage}\\
Lemma~\ref{lem:st} & \code{Adelic.changeOfBasis_finite}\\
Theorem~\ref{th:scales}, normalized floors & \code{AlgebraicSeparation.ratios}\\
\quad Unnormalized floors & \code{AlgebraicSeparation.arbitrary_scales}\\
\quad Integral span & \code{AlgebraicSeparation.floors}\\
\quad Chosen basis & \code{AlgebraicSeparation.chosen_scales}\\
Corollary~\ref{cor:fixed}, general scales & \code{General.eventual_nonvanishing}\\
 & \code{General.valuation_tendsto}\\
Corollary~\ref{cor:fixed}, fixed powers & \code{Base.fixedNonvanishing}, \code{Mixed.log_growth}\\
Theorem~\ref{th:gcd} & \code{General.gcd_tendsto}\\
Lemma~\ref{lem:red} & \code{Base.exists_error_subtuple}\\
Lemma~\ref{lem:ind} & \code{independentExclusion}\\
Proposition~\ref{prop:den} & \code{denominator_obstruction}\\
Corollary~\ref{cor:error} & \code{eventual_error_gap}, \code{eventual_error_gap_all}\\
\bottomrule
\end{tabular}
\end{center}

Lean proves the ultrafilter form of Theorem~\ref{th:scales}.
A generic subsequence gives the first form by taking a nonprincipal
ultrafilter containing its indices. The sequence field embeds in the
field of germs, since each nonzero element is eventually nonzero there.
After splitting by weight, the formal proof uses binomial translation
between the two lists and induction on the total floor degree. This
keeps the linear algebra over $\Q$.

For Lemma~\ref{lem:ind} the formal proof divides the evaluation vector
by $P$ at the start. The congruence makes the quotients $S$-integral.
In the second block it inserts a fixed factor $X^q$ and uses the
specialization at $Y_0=0$ in the error coordinates at infinity.
Choosing $q$ before the degree cutoff absorbs the cost of the fixed
polynomials. This proof does not require an estimate for $R_S(P)$.

In the namespace \code{FloorCertificate}, the statements of
\code{transfer} and \code{three_stage} use only Lean and mathlib definitions.
An independent statement of the transfer equivalence for Comparator
is in \href{https://github.com/ixixi/rational-power-floor-rigidity/blob/paper-20261224/TransferReview/Challenge.lean}{\code{TransferReview/Challenge.lean}}.
See \code{checks/Verify.lean} for the type and axiom checks.
We give no effective threshold and make no claim about the irrationality
of any individual prime-representing constant.

\small
\paragraph{Use of AI.}
OpenAI Codex assisted with the arguments, manuscript and Lean proofs.
Gemini suggested clarifications on the change of coordinates, the three
stages and the degree bound in Corollary~\ref{cor:fixed}.

\end{document}